\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{float}
\usepackage{alltt}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\fl}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1 \right\rceil}

\title[Nim-values of two-move and symmetric three-move vector subtraction games]{Nim-values of two-move and symmetric\\ three-move vector subtraction games,\\ with machine-checked proofs}
\author{Shubham Hemant Chakrawar}
\date{November 2026}

\begin{document}

\begin{abstract}
In a vector subtraction game a token sits at a point of $\N^n$, a move subtracts one of finitely many fixed vectors, and
the player who cannot move loses. For the symmetric three-move game $T(a,b)$ with moves $(a,b)$, $(b,a)$,
$(a+b,a+b)$, Larsson, Saha and Yokoo determined the winner when $b\le 2a$; for $b>2a$ they show pictures of two games and
leave the analysis open, and we know of no solution of any such game in the literature. We show that these games are
governed by a translation: for an explicit vector $w$ depending on $a$ and $b$, the Sprague--Grundy value is unchanged
under translation by $w$ above the diagonal, and is periodic along the diagonal in a band next to it. A reduction
theorem, proved for all $a\le b$, says that both statements hold everywhere once they hold on an explicit finite
window, so that they determine the game from a finite table. We prove the two statements
(i) for every $m\ge 2$ when $a\le 3$ and $(2m-1)a\le b\le 2ma$;
(ii) for every $a$ when $2\le m\le 14$ and $(2m-1)a\le b\le 2ma$;
(iii) for $1792$ individual games, of which $862$ lie in the complementary ranges $2ma<b<(2m+1)a$, where a single
formula for $w$ fits every game tested and the general statement remains a conjecture.
We also complete the known cases: the full Sprague--Grundy values of every two-move game in every dimension, by a
three-case parity rule, and of $T(a,b)$ for $a\le b\le 2a$.
The reduction theorem, the two complete cases and $72$ of the individual games are formally verified in Lean~4 with
Mathlib. Results (i) and (ii) rest on an SMT solver and the other individual games on a short program; for each claim
the paper states which check stands behind it.
\end{abstract}

\maketitle

\section{Introduction}

Place a token on a square of the quarter-plane $\N^2$ and fix $1\le a\le b$. Two players alternately move the token by
subtracting $(a,b)$, $(b,a)$ or $(a+b,a+b)$, staying inside the quarter-plane; whoever cannot move loses. This is the
symmetric three-move game $T(a,b)$ of Larsson, Saha and Yokoo~\cite{LSY}. They determined its losing positions for
$b\le 2a$. For $b>2a$ they print the computed boards of $T(1,5)$ and $T(2,5)$ and remark that these games ``have more
complexity''; no rule is given, and we have found no solution of any game $T(a,b)$ with $b>2a$ in the literature.

Figure~\ref{f:intro} shows one of those two boards, now with all Sprague--Grundy values. The picture looks irregular, but
the two framed windows are identical. This is the phenomenon the paper is about: \emph{above the diagonal the board
repeats under one translation vector $w$, and next to the diagonal it repeats along the diagonal with period the sum of
the two coordinates of $w$.} Together with the symmetry $x\leftrightarrow y$ these two statements, called (A) and (B)
below, reduce the whole infinite board to a finite table.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.50\textwidth]{figs/intro.pdf}
\caption{Sprague--Grundy values of $T(2,5)$, one of the two games shown without analysis in~\cite{LSY}. The two framed
$22\times22$ windows differ by the translation $w=(22,34)$ and carry the same values; by Theorem~\ref{t:quad} this holds
for every position with $y\ge x+2$. The dotted line is the diagonal.}\label{f:intro}
\end{figure}

\smallskip\noindent\textbf{Main results.} The vector $w$ is explicit. Write $u=(a,b)$ and $v=(b,a)$. Every $b\ge a$ satisfies exactly one of
$(2m-1)a\le b\le 2ma$ (the \emph{linear ranges}) and $2ma<b<(2m+1)a$ (the \emph{quadratic ranges}) for an integer
$m\ge 1$. In the first case $w=2m\,u+v$; in the second $w=2(b-ma)\,u+a\,v$, and the translation is valid from a small
distance above the diagonal on.
\begin{itemize}
\item \emph{A finite check suffices} (Theorem~\ref{t:reduce}, in Lean). For all $a\le b$, statements (A) and (B) hold on
the whole board as soon as they hold on an explicit finite window.
\item \emph{All ratios, small $a$} (Corollary~\ref{c:a3}). For $a\le 3$, (A) and (B) hold in every linear range, for all
$m$. In particular every game $T(1,b)$ is solved, and with it every game in which $a$ divides $b$.
\item \emph{All $a$, bounded ratio} (Theorem~\ref{t:m2}). For $2\le m\le 14$, that is for $3a\le b\le 28a$ within the
linear ranges, (A) and (B) hold for every $a$.
\item \emph{Individual games} (Theorems~\ref{t:inst} and~\ref{t:quad}, Proposition~\ref{p:more}). (A) and (B), or their
analogues with a margin in the quadratic ranges, hold in $1792$ individual games with $b>2a$, $862$ of them in quadratic ranges. One
formula for $w$ fits all of them; that it does so for every $b>2a$ is Conjecture~\ref{cj:quad} and
Conjecture~\ref{cj:AB}.
\end{itemize}
We also complete the cases that were known at the level of winning and losing: every two-move game in every dimension
(Theorem~\ref{t:two}) and $T(a,b)$ for $a\le b\le 2a$ (Theorem~\ref{t:three}), both with full Sprague--Grundy values
and both in Lean.

The reduction theorem, the two completed cases and $72$ of the individual games are checked by the Lean
kernel. The results for small $a$ and for bounded ratio rest on an SMT solver, and the remaining individual games on a short program. Sections~\ref{ss:status},
\ref{s:lean} and~\ref{s:limits} say precisely what has to be trusted for each claim, and Section~\ref{ss:novelty} what
we do and do not know about novelty.

\subsection{The games}
Let $S\subset\N^n\setminus\{0\}$ be finite. In the \emph{vector subtraction game} with move set $S$, a position is a point
$x\in\N^n$, a move replaces $x$ by $x-s$ for some $s\in S$ with $s\le x$ coordinatewise, and a player with no move loses.
These games go back to Golomb~\cite{Golomb}; in dimension one they are the classical subtraction
games~\cite{WW}. The \emph{Sprague--Grundy value} (or \emph{nim-value}) $\G(x)$ is defined by
\[
  \G(x)=\mex\{\G(x-s) : s\in S,\ s\le x\},
\]
where $\mex$ of a finite set of non-negative integers is the least non-negative integer not in it
\cite{Sprague,Grundy}. The player to move loses exactly when $\G(x)=0$ (a \emph{$P$-position}), and the
values, not only the $P$-positions, are what is needed to play sums of games~\cite{WW,Siegel}.

We study two families:
\begin{itemize}
\item \emph{two-move games} $S=\{u,v\}$ in any dimension, with the \emph{leaper} $u=(a,b)$, $v=(b,a)$ in $\N^2$ as the
      guiding example;
\item the \emph{symmetric additive three-move game} $T(a,b)$ on $\N^2$, with $S=\{u,v,u+v\}$, $u=(a,b)$, $v=(b,a)$, $1\le a\le b$.
\end{itemize}

\subsection{What was known}\label{ss:known}
Larsson, Saha and Yokoo~\cite{LSY} study the \emph{outcomes} ($P$-positions) of vector subtraction games. For two-move
games they give a complete outcome solution, based on the principle that $x$ is a $P$-position if and only if $x+u+v$ is
(their Lemma~2 and Theorem~31). For $T(a,b)$ with $b\le 2a$ they describe the $P$-positions by update rules along the
vectors $(2a+b,2b+a)$ and $(2b+a,2a+b)$ (their Proposition~47); the proof is written for $(a,b)=(1,2)$ and the general case
is left to the reader. For $b>2a$ they show pictures of $T(1,5)$ and $T(2,5)$ (their Figures~16 and~18), remark that these
``have more complexity'' but appear to ``settle in periodic patterns'', and conjecture that every three-move game has an
outcome segmentation (their Conjecture~49). They do not consider nim-values.

Danai, Ellis and Thanatipanonda~\cite{DET} prove, as their Lemma~3.2, that the nim-values of a two-move vector
subtraction game satisfy $\G(x+u+v)=\G(x)$. The rest of their paper concerns subtraction--transfer games, which do not
include $T(a,b)$.

In dimension one, the game with moves $\{a,b,a+b\}$ is treated in \emph{Winning Ways}~\cite{WW}, and Larsson and
Manabe~\cite{LM} recently determined its nim-values in what they call the primitive quadratic regime.

The game $T(a,b)$ can also be read as a game of king moves on a Young diagram (Remark~\ref{r:king}). Gottlieb, Krnc and
Mur\v{s}i\v{c}~\cite{GKM} study king moves on Young diagrams; they give the nim-values for rectangles (a result of
Berlekamp) and for some staircases with square steps, and remark that general staircases may be out of reach. The
diagrams arising from $T(a,b)$ are not among the families they treat.

\subsection{Results in detail}
All results below except items (6) and (8)--(11) are proved in Lean (Section~\ref{s:lean}). Write $c=b-a$.

\begin{enumerate}
\item \textbf{Two-move games (Theorem~\ref{t:two}).} For every $u,v\in\N^n\setminus\{0\}$ the value $\G(x)$ is given by a
three-case parity rule. This adds the values $1$ and $2$ to the outcome solution of~\cite{LSY}; given the periodicity
lemma of~\cite{DET} the proof is short.
\item \textbf{The leaper (Corollary~\ref{c:leaper}, Theorem~\ref{t:band}).} A closed form in floors, and a sharp
\emph{band-width law}: $\G(x,y)$ equals the value of the one-heap game $\{a,b\}$ at $\min(x,y)$ whenever
$|x-y|\ge (b-a)\lceil b/a\rceil$, and this bound cannot be lowered.
\item \textbf{$T(a,b)$ for $a\le b\le 2a$ (Theorem~\ref{t:three}).} Explicit values in the region where neither
$(2a+b,a+2b)$ nor its mirror image fits; invariance of all values under translation by $(2a+b,a+2b)$ for
$x\le y+2c$; and period $3(a+b)$ along the diagonal for $|x-y|\le 2c$. The case $\G=0$ recovers Proposition~47
of~\cite{LSY}, now with a proof for all $a\le b\le 2a$.
\item \textbf{$T(a,b)$ for all $a\le b$ (Theorems~\ref{t:class}--\ref{t:reduce}).} Values depend on a position only
through the lattice combinations $aI+bJ$ below each coordinate; values are eventually constant along rows; and a
translation statement (A) together with a diagonal-period statement (B) hold everywhere once they hold on a finite window.
A variant allows the translation to fail in a strip of fixed width above the diagonal.
\item \textbf{Solved games with $b>2a$ (Theorem~\ref{t:inst}).} For $m\in\{2,3,4\}$, $a\le 5$ and
$(2m-1)a\le b\le 2ma$, statements (A) and (B) hold with translation vector $(2ma+b,2mb+a)$ and diagonal period
$(2m+1)(a+b)$. Each of these $60$ games ($33$ up to scaling) is thereby determined by a finite table. This includes $T(1,5)$,
one of the two games pictured in~\cite{LSY}.
\item \textbf{All games with $(2m-1)a\le b\le 2ma$, $2\le m\le 14$ (Theorem~\ref{t:m2}).} Statements (A) and (B) hold for
every such pair. Its finite hypotheses are verified for all parameters by an SMT solver, not in Lean.
\item \textbf{Solved games in the remaining ranges (Theorem~\ref{t:quad}).} For $12$ coprime pairs with
$2ma<b<(2m+1)a$, including $T(2,5)$, the other game pictured in~\cite{LSY}, the analogous statements hold with the
translation vector $2(b-ma)\,u+a\,v$, at distance at least $D$ above the diagonal for an explicit small $D$.
\item \textbf{Further single games (Proposition~\ref{p:more}).} The statements of item (5) for $870$ more coprime pairs, with $m$ up to $100$, and those of item (7) for $862$ coprime pairs in all (the twelve of item (7) among them); verified by a program, not in Lean.
\item \textbf{All games $T(1,b)$ (Theorem~\ref{t:a1}).} Statements (A) and (B) for every $b\ge 3$, hence for every $m$; verified by an
SMT solver, not in Lean. By item (4) this determines every game whose ratio $b/a$ is an integer.
\item \textbf{All games $T(2,4m-1)$ (Theorem~\ref{t:a2}).} Statements (A) and (B) for every $m\ge 2$; verified by an SMT solver, not in Lean.
\item \textbf{All games $T(3,6m-2)$ and $T(3,6m-1)$ (Theorem~\ref{t:a3}).} Statements (A) and (B) for every $m\ge 2$; SMT solver, not in Lean. With items (9), (10) and (4) this settles every linear range with $a\le 3$ (Corollary~\ref{c:a3}).
\end{enumerate}

Section~\ref{s:conj} states what we could \emph{not} prove: the statements of items (5) and (7) for all $a,b$ in the
respective ranges not covered by items (6) and (8)--(11), a local rule describing how values change under the translation below the diagonal, and a
classification of the games with $3a<b<4a$ into five shapes.

\subsection{Status of each claim}\label{ss:status}
We separate four kinds of claim.

\emph{Machine-checked in Lean.} Theorems~\ref{t:two}, \ref{t:band}, \ref{t:three}, \ref{t:class}, \ref{t:sat},
\ref{t:reduce} and~\ref{t:reduceD}, Corollary~\ref{c:leaper}, Lemma~\ref{l:opts} for $T(a,b)$, the existence and uniqueness of the
Sprague--Grundy function of each game, and Theorems~\ref{t:inst} and~\ref{t:quad} for each of the $60+12$ games
separately. These depend on the axioms \lean{propext}, \lean{Quot.sound} and, for the two-move games and
Theorem~\ref{t:three}, \lean{Classical.choice}, and on no others; the $72$ single-game theorems use only the first two.

\emph{Computer-assisted, not in Lean.} Theorems~\ref{t:m2}, \ref{t:a1}, \ref{t:a2} and~\ref{t:a3} and Proposition~\ref{p:more}. Each combines a Lean theorem
(\lean{certifiedD}, \lean{certifiedQ}) with a verification outside Lean: by the SMT solver Z3 for the theorems, by a
program using an array library for the proposition.

\emph{Proved on paper only.} The corollary following Theorem~\ref{t:inst} and the corresponding paragraph after
Theorem~\ref{t:quad} (each game is determined by a finite table); the passage from the pairs listed in
Theorems~\ref{t:inst} to their multiples and back via Theorem~\ref{t:class}; and Remark~\ref{r:king}. The proofs
printed in Sections~3--5 are summaries of the Lean proofs; where they differ, the Lean proof is the authority.

\emph{Checked numerically only.} Everything in Section~\ref{s:conj}, including Conjectures~\ref{cj:AB}--\ref{cj:quad};
the statement in Section~6 that, in the games searched, the translation vectors are exactly the multiples of
\eqref{e:wq}; and the remarks that statement~(A) fails just below the diagonal.

\subsection{On novelty}\label{ss:novelty}
We searched for the statements above in~\cite{LSY}, \cite{DET}, \cite{LM}, \cite{GKM}, the papers citing them that we could
find, and recent arXiv submissions on subtraction games (November 2026), and did not find them. The search was not exhaustive and no
specialist has yet reviewed the claim. Items (1)--(3) are refinements of known outcome results, and item (1) in
particular is a short step from~\cite{DET}. To our knowledge items (4)--(7) contain the first proved solutions of
games $T(a,b)$ with $b>2a$. A formal proof establishes correctness, not novelty.

\section{Preliminaries}

For a game with move set $S$ on $\N^n$, a function $G:\N^n\to\N$ is a \emph{Sprague--Grundy function} if for every $x$:
(i) $G(x-s)\ne G(x)$ for every $s\in S$ with $s\le x$, and (ii) for every $w<G(x)$ there is $s\in S$, $s\le x$, with
$G(x-s)=w$. Since every move decreases the coordinate sum, induction shows that exactly one such function exists; we
denote it by $\G$. We use the following two consequences repeatedly.

\begin{lemma}[mex test]\label{l:mex}
If a number $m$ satisfies {\rm (i)} and {\rm (ii)} at $x$ in place of $\G(x)$, then $\G(x)=m$.
\end{lemma}

\begin{lemma}[equal options]\label{l:opts}
Let $x,x'$ be positions from which the same moves $s\in S$ are available. If $\G(x-s)=\G(x'-s)$ for each of them, then
$\G(x)=\G(x')$.
\end{lemma}

For $T(a,b)$ the move set is symmetric under exchanging coordinates, hence $\G(x,y)=\G(y,x)$.

\begin{remark}[king moves on a Young diagram]\label{r:king}
The positions reachable from $P=(x,y)$ in $T(a,b)$ are the points $P-Iu-Jv$ with $(I,J)$ in
$R(P)=\{(I,J)\in\N^2: aI+bJ\le x,\ bI+aJ\le y\}$, and a move increases $I$, or $J$, or both, by one. So $\G(P)$ is the value, at
the corner cell, of the game in which a king steps right, up or diagonally inside the Young diagram $R(P)$, a region cut out
by two lines of slopes $-a/b$ and $-b/a$. We do not use this description in the proofs.
\end{remark}
Throughout, $u=(a,b)$, $v=(b,a)$, $s=u+v$ and $c=b-a$.

\section{Two-move games}

\begin{theorem}\label{t:two}
Let $u,v\in\N^n\setminus\{0\}$ and $x\in\N^n$. Let $k$ be the largest integer with $k(u+v)\le x$, put $x_0=x-k(u+v)$, and
let $m_u$ (resp.\ $m_v$) be the largest integer $j$ with $ju\le x_0$ (resp.\ $jv\le x_0$). Then
\[
  \G(x)=\begin{cases}
   0 & \text{if $m_u$ and $m_v$ are both even},\\
   2 & \text{if one of them is odd and the other is even and positive},\\
   1 & \text{otherwise.}
  \end{cases}
\]
\end{theorem}

\begin{proof}
\emph{Step 1: $\G(x+u+v)=\G(x)$.} This is Lemma~3.2 of~\cite{DET}; we include the argument, by induction on the coordinate
sum of $x$. Values lie in $\{0,1,2\}$, since there are two moves. Put $z=x+u+v$; its options are $x+u$ and $x+v$, and $x$
is an option of both.

If $\G(x)=0$, both options of $z$ have positive value, so $\G(z)=0$.

If $\G(x)=1$, some option of $x$ has value $0$, say $x-u$. Then $x+v-u$ is a position with the option $x-u$, so its value
is not $0$; hence both options of $x+v$, namely $x$ and $x+v-u$, are non-zero, and $\G(x+v)=0$. Thus $\G(z)\ne 0$. Also
$\G(x+u)\ne 1$ because $x$ is an option of $x+u$. So the options of $z$ have values $0$ and an element of $\{0,2\}$,
and $\G(z)=1$.

If $\G(x)=2$, both $x-u$ and $x-v$ exist and their values are $0$ and $1$ in some order. By induction
$\G(x+v)=\G(x-u)$ and $\G(x+u)=\G(x-v)$, so the options of $z$ have values $0$ and $1$, and $\G(z)=2$.

\emph{Step 2: the value at $x_0$.} By Step~1, $\G(x)=\G(x_0)$, and $u+v\not\le x_0$. Consider the positions $x_0-ju$,
$1\le j\le m_u$. From none of them is $v$ available, since $ju+v\le x_0$ would give $u+v\le x_0$; and $u$ is available
exactly when $j<m_u$. So play from $x_0-ju$ is forced and lasts $m_u-j$ moves, and $\G(x_0-ju)=(m_u-j)\bmod 2$. The same holds
with $u$ and $v$ exchanged. Hence the options of $x_0$ have the values $(m_u-1)\bmod 2$ (present if $m_u\ge 1$) and
$(m_v-1)\bmod 2$ (present if $m_v\ge 1$), and taking the mex gives the three cases.
\end{proof}

The set $\{\G=0\}$ is the outcome solution of~\cite{LSY}. The statement and proof do not depend on the dimension; in Lean,
positions are functions $\iota\to\N$ for an arbitrary finite index type $\iota$.

\subsection{The leaper}
Now let $n=2$, $u=(a,b)$, $v=(b,a)$ with $1\le a\le b$. For a position $(x,y)$ put
\[
  r=\min(x,y)\bmod (a+b),\qquad d=|x-y|,\qquad Y=r+d,\qquad K=\min\bigl(\fl{r/a},\fl{Y/b}\bigr).
\]

\begin{corollary}[closed form]\label{c:leaper}
$\G(x,y)=K\bmod 2$ if $r<b$, and $\G(x,y)=2-(K\bmod 2)$ if $r\ge b$.
\end{corollary}

\begin{proof}
By symmetry let $x\le y$. Then $k=\fl{x/(a+b)}$ and $x_0=(r,Y)$, so $m_u=K$ and $m_v=\min(\fl{r/b},\fl{Y/a})$. Since
$r<a+b\le 2b$, $\fl{r/b}\in\{0,1\}$. If $r<b$ then $m_v=0$ and Theorem~\ref{t:two} gives $K\bmod 2$. If $r\ge b$ then
$Y\ge r\ge a$, so $m_v=1$, and $K\ge 1$; Theorem~\ref{t:two} gives $1$ for $K$ odd and $2$ for $K$ even.
\end{proof}

For $b\le 2a$ this can be rewritten as a sum of two thresholds,
$\G(x,y)=[\,r+\min(d,c)\ge b\,]+[\,r+\min((d-c)^+,c)\ge a+b\,]$, where $[\cdot]$ is $1$ if the statement holds and $0$
otherwise; this form is also verified in Lean, and it fails for every $b>2a$ we tested.

Let $g$ be the Sprague--Grundy function of the one-heap subtraction game with moves $\{a,b\}$. By Theorem~\ref{t:two} in
dimension one, $g(n)=t\bmod 2$ if $\rho<b$ and $g(n)=2-(t\bmod 2)$ if $\rho\ge b$, where $\rho=n\bmod(a+b)$ and $t=\fl{\rho/a}$.

\begin{theorem}[band-width law]\label{t:band}
Let $D_0=(b-a)\cl{b/a}$. If $|x-y|\ge D_0$ then $\G(x,y)=g(\min(x,y))$. If $a<b$, there is a position with
$|x-y|=D_0-1$ and $\G(x,y)\ne g(\min(x,y))$.
\end{theorem}

\begin{proof}
Compare Corollary~\ref{c:leaper} with the formula for $g$: both use the same case distinction on $r$, with $K$ in place
of $t=\fl{r/a}$. So $\G(x,y)=g(\min(x,y))$ if and only if $K\equiv t\pmod 2$, which certainly holds when $\fl{Y/b}\ge t$,
that is when $r+d\ge tb$. As $r\ge ta$, it suffices that $d\ge t(b-a)$, and $t\le\fl{(a+b-1)/a}=\cl{b/a}$.
For sharpness take $x=a\cl{b/a}$, $y=x+D_0-1$. Then $x<a+b$, so $r=x$ and $t=\cl{b/a}$, while $Y=tb-1$ and $K=t-1$.
\end{proof}

Figure~\ref{f:leaper} shows the band for $(a,b)=(2,5)$.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.46\textwidth]{figs/leaper.pdf}
\caption{Nim-values of the two-move game $\{(2,5),(5,2)\}$. Outside the two lines $|x-y|=D_0=9$ the value depends only on
$\min(x,y)$ (Theorem~\ref{t:band}).}\label{f:leaper}
\end{figure}

\section{The three-move game for \texorpdfstring{$a\le b\le 2a$}{a <= b <= 2a}}\label{s:easy}

Let $w_1=2u+v=(2a+b,\,a+2b)$ and $w_2=u+2v$. For a position $(x,y)$ let $L(x,y)\in\{0,1,2,3\}$ be the number of true
statements among
\begin{enumerate}
\item $u\le(x,y)$ or $v\le(x,y)$;
\item $2u\le(x,y)$ or $u+v\le(x,y)$ or $2v\le(x,y)$;
\item $3u\le(x,y)$ or $3v\le(x,y)$.
\end{enumerate}

\begin{theorem}\label{t:three}
Let $1\le a\le b\le 2a$ and let $\G$ be the Sprague--Grundy function of $T(a,b)$.
\begin{enumerate}
\item[(a)] \emph{(corner values)} If neither $w_1\le(x,y)$ nor $w_2\le(x,y)$, then $\G(x,y)=L(x,y)$.
\item[(b)] \emph{(translation)} If $x\le y+2c$, then $\G\bigl((x,y)+w_1\bigr)=\G(x,y)$. By symmetry, if $y\le x+2c$ then
$\G\bigl((x,y)+w_2\bigr)=\G(x,y)$.
\item[(c)] \emph{(diagonal period)} If $|x-y|\le 2c$, then $\G\bigl(x+3(a+b),\,y+3(a+b)\bigr)=\G(x,y)$.
\item[(d)] \emph{(formula above the diagonal)} For $\rho<2a+b$, $\rho\le Y+2c$ and $k\ge 0$,
$\G\bigl(\rho+k(2a+b),\,Y+k(a+2b)\bigr)=L(\rho,Y)$, and this equals $\fl{\rho/a}$ when $Y\ge 3b$.
\end{enumerate}
In particular {\rm (a)} and {\rm (b)} determine every value.
\end{theorem}

For $\G=0$ this is the description of the $P$-positions in Proposition~47 of~\cite{LSY}, with the same vectors $w_1,w_2$.
Part~(d) says that far above the diagonal the game behaves like a one-heap game with period $2a+b$ in $x$.

Figure~\ref{f:three} (left) shows $T(2,3)$.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.92\textwidth]{figs/three.pdf}
\caption{Nim-values of $T(2,3)$ and $T(1,3)$. The arrows are the translation vector and its mirror image: $(7,8)$ on
the left (Theorem~\ref{t:three}), $(7,13)$ on the right (Theorem~\ref{t:inst}). On the right the dashed lines bound the
band $|x-y|<6$, in which the values have period $20$ along the diagonal.}\label{f:three}
\end{figure}

\begin{proof}[Proof outline]
Parts (c) and (d) follow from (a) and (b): $w_1+w_2=3(a+b)(1,1)$, and in the band $|x-y|\le 2c$ one of the two
translations applies to $(x,y)$ and the other to its translate; (d) is an induction on $k$.

Parts (a) and (b) are proved together by strong induction on $x+y$, in the form
\begin{itemize}
\item[(R)] if neither $w_1$ nor $w_2$ fits in $(x,y)$, then $\G(x,y)=L(x,y)$;
\item[(T)] if $w_1\le(x,y)$ and $x\le y+c$, then $\G(x,y)=\G\bigl((x,y)-w_1\bigr)$.
\end{itemize}
Since the two coordinates of $w_1$ differ by $c$, statement (T) for all such positions is exactly (b).

\emph{Step {\rm (R)}.} By Lemma~\ref{l:mex} it suffices that $L$ satisfies the mex rule on the region: for each available
move the option lies in the region and has a different $L$, and every smaller value is attained. Both are statements about
finitely many linear inequalities in $a,b,x,y$.

\emph{Step {\rm (T)}, on or above the diagonal.} Write the position as $Q+w_1$ with $Q=(q_1,q_2)$, $q_1\le q_2+c$. If
$u+v\le Q$, all three moves are available at $Q$ and at $Q+w_1$, the options of $Q+w_1$ are the translates of the options of
$Q$, each of these satisfies the hypothesis of (T), and Lemma~\ref{l:opts} applies. Otherwise $Q$ is near a wall; then
$\G(Q)=L(Q)$ by (R), each option of $Q+w_1$ is reduced by (T), its mirror image, or (R) to an explicit value of $L$, and
it remains to check the mex rule for these three values against $L(Q)$, again a finite case analysis.

\emph{Step {\rm (T)}, below the diagonal} ($y<x\le y+c$). The mirror image of the position lies above the diagonal, so by
the previous step $\G(x,y)=\G\bigl((x,y)-w_2\bigr)$. If $y\ge 3(a+b)$, applying (T) to $(x,y)-w_2$ and its mirror
image to $(x,y)-w_1$ shows that both equal $\G\bigl((x,y)-w_1-w_2\bigr)$. If $y<3(a+b)$, both $(x,y)-w_1$ and
$(x,y)-w_2$ lie in the region of (R), and the claim becomes the identity $L\bigl((x,y)-w_1\bigr)=L\bigl((x,y)-w_2\bigr)$.

The three case analyses are carried out in Lean by linear integer arithmetic (the \lean{omega} decision procedure); the
largest, the existence half of the mex rule in Step~(R), is split into $18$ cases. We do not reproduce them here.
\end{proof}

\section{The three-move game for all \texorpdfstring{$a\le b$}{a <= b}: structure and reduction}

In this section $1\le a\le b$ is arbitrary.

\begin{theorem}[class transfer]\label{t:class}
Let $\G$ and $\G'$ be the Sprague--Grundy functions of $T(a,b)$ and $T(a',b')$. Suppose $x,x'$ satisfy
$aI+bJ\le x\iff a'I+b'J\le x'$ for all $I,J\ge 0$, and that $y,y'$ satisfy the same condition. Then $\G(x,y)=\G'(x',y')$.
\end{theorem}

\begin{proof}
Induction on $x+y$. The cases $(I,J)=(1,0),(0,1),(1,1)$ show that the same moves are available at $(x,y)$ and at
$(x',y')$. The hypothesis is preserved when corresponding combinations are subtracted from $x$ and $x'$, so corresponding
options again satisfy it, and Lemma~\ref{l:mex} applies.
\end{proof}

In particular $\G(x,y)$ depends on $x$ only through the set $\{(I,J):aI+bJ\le x\}$, and
$\G_{ka,kb}(x,y)=\G_{a,b}(\fl{x/k},\fl{y/k})$ for every $k\ge 1$, so it is enough to study coprime $a,b$.

\begin{theorem}[saturation]\label{t:sat}
If $y\ge b\fl{x/a}$ and $y'\ge b\fl{x/a}$, then $\G(x,y)=\G(x,y')$.
\end{theorem}

\begin{proof}
Induction on $x$. Under the hypothesis a move is available at $(x,y)$ exactly when its first coordinate fits in $x$, and
likewise at $(x,y')$. For each of the three moves the options again satisfy the hypothesis, because
$b\fl{(x-a)/a}=b\fl{x/a}-b$, $b\fl{(x-b)/a}\le b\fl{x/a}-b$ and $b\fl{(x-a-b)/a}\le b\fl{x/a}-2b$. Now use Lemma~\ref{l:opts}.
\end{proof}

Fix integers $p,r$ with
\begin{equation}\label{e:pr}
  p\ge a+b,\qquad r-p\ge 2c,
\end{equation}
and put $w=(p,r)$, $q=p+r$, $W=r-p$. Consider the statements
\begin{itemize}
\item[(A)] $\G(x+p,\,y+r)=\G(x,y)$ for all $y\ge x$;
\item[(B)] $\G(x+q,\,y+q)=\G(x,y)$ for all $p\le x\le y<x+W$.
\end{itemize}
(A) is a translation on and above the diagonal; (B) is a period along the diagonal inside the band $0\le y-x<W$.

\begin{theorem}[reduction to a finite window]\label{t:reduce}
Assume \eqref{e:pr}. Suppose that
\begin{itemize}
\item[(H1)] {\rm (A)} holds for all $x<a+b$;
\item[(H2)] {\rm (A)} holds whenever $a+b\le x<2p+r+a+b$ and $0\le y-x<c$;
\item[(H3)] {\rm (B)} holds whenever $p\le x<2p+b$.
\end{itemize}
Then {\rm (A)} and {\rm (B)} hold in full.
\end{theorem}

\begin{proof}
We prove (A) at $P=(x,y)$ and (B) at $P$ by strong induction on the coordinate sum of the larger of the two points
involved, $P+w$ respectively $P+(q,q)$. ``By induction'' refers to instances with a smaller sum.

\emph{{\rm (A)} at $P$, $y\ge x$.} If $x<a+b$ this is (H1). Let $x\ge a+b$; then all three moves are available at $P$ and at
$P+w$.

If $y-x\ge c$, the options $P-u$, $P-v$, $P-s$ all lie on or above the diagonal. The options of $P+w$ are their translates
by $w$, so by induction they have the same values, and Lemma~\ref{l:opts} gives $\G(P+w)=\G(P)$.

If $0\le y-x<c$ and $x<2p+r+a+b$, this is (H2).

Let $0\le y-x<c$ and $x\ge 2p+r+a+b$. Here $P-u$ lies below the diagonal, where (A) is not available. Put $P'=P-(q,q)$.
We show $\G(P+w)=\G(P'+w)$; then $\G(P'+w)=\G(P')$ by induction (A), and $\G(P')=\G(P)$ by induction (B), since $P'$ lies
in the band with first coordinate at least $p$. To compare $P+w$ and $P'+w$ we compare options (Lemma~\ref{l:opts}).
\begin{itemize}
\item The $u$-options $P+w-u$ and $P'+w-u$ differ by $(q,q)$, and for both the difference of coordinates is
$(y-x)+W-c\in[W-c,W)\subset[0,W)$. They are equal by induction (B).
\item The $v$-options are $(P-v)+w$ and $(P'-v)+w$, with $P-v$ and $P'-v$ above the diagonal; by induction (A) their values
are $\G(P-v)$ and $\G(P'-v)$. These points differ by $(q,q)$ and have coordinate difference $(y-x)+c\in[c,2c)\subset[0,W)$,
so they are equal by induction (B).
\item The $s$-options are treated like the $v$-options, with coordinate difference $y-x$.
\end{itemize}

\emph{{\rm (B)} at $P$, $p\le x\le y<x+W$.} If $x<2p+b$ this is (H3). Let $x\ge 2p+b$. We compare the options of $P+(q,q)$
with those of $P$.
\begin{itemize}
\item $P-u$ has coordinate difference $(y-x)-c\in[-c,W-c)$. If it is non-negative, induction (B) applies to $P-u$. If it is
negative, the mirror image of $P-u$ has difference in $(0,c]\subset[0,W)$, and induction (B) applies to the mirror image.
\item $R=P-v$ has coordinate difference $(y-x)+c\in[c,W+c)$. If it is less than $W$, induction (B) applies. Otherwise $R$
lies above the band; then $R-w$ has coordinate difference in $[0,c)$ and first coordinate $x-b-p\ge p$, and
\[
  \G\bigl(R+(q,q)\bigr)=\G\bigl((R-w)+(q,q)+w\bigr)=\G\bigl((R-w)+(q,q)\bigr)=\G(R-w)=\G(R),
\]
using induction (A), then (B), then (A).
\item $P-s$ has the same coordinate difference as $P$, and induction (B) applies.
\end{itemize}
In each case the option values agree, and Lemma~\ref{l:opts} gives $\G(P+(q,q))=\G(P)$.
\end{proof}

\begin{remark}
(H2) and (H3) concern finitely many positions. (H1) concerns the strip $x<a+b$, which is infinite, but by
Theorem~\ref{t:sat} the values $\G(x,y)$ and $\G(x+p,y+r)$ are constant in $y$ from an explicit bound on, so (H1) is also
a finite check.
\end{remark}

For the ranges $2ma<b<(2m+1)a$ we need a variant in which the translation is only claimed at distance at least $D$ above
the diagonal, and the diagonal period only from $x\ge X_0$ on. For integers $D,X_0\ge 0$ consider
\begin{itemize}
\item[(A$_D$)] $\G(x+p,\,y+r)=\G(x,y)$ for all $y\ge x+D$;
\item[(B$_D$)] $\G(x+q,\,y+q)=\G(x,y)$ for all $X_0\le x\le y<x+W+D$.
\end{itemize}

\begin{theorem}[reduction with a margin]\label{t:reduceD}
Assume \eqref{e:pr}. Suppose that {\rm (A$_D$)} holds for all $x<a+b$, and whenever $a+b\le x<X_0+q+a+b$ and
$D\le y-x<D+c$, and that {\rm (B$_D$)} holds whenever $X_0\le x<X_0+p+b$. Then {\rm (A$_D$)} and {\rm (B$_D$)} hold in full.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{t:reduce} goes through with every coordinate difference shifted by $D$ where (A) is used, the
band $[0,W)$ replaced by $[0,W+D)$, and the bound $x\ge p$ in (B) replaced by $x\ge X_0$. For (A$_D$) at $P$ with
$D\le y-x<D+c$ and $x\ge X_0+q+a+b$, the $u$-options of $P+w$ and $P'+w$ have coordinate difference in $[D+W-c,D+W)$,
the $v$-options are translates of points with difference in $[D+c,D+2c)$, and the $s$-options of points with difference in
$[D,D+c)$; all of these lie in $[D,W+D)$, where both (A$_D$) and (B$_D$) are available by induction. For (B$_D$) at $P$,
when $P-v$ lies above the band, $R-w$ has coordinate difference in $[D,D+c)$, and the same chain of equalities applies.
Theorem~\ref{t:reduce} is the case $D=0$, $X_0=p$.
\end{proof}

\section{Solved games with \texorpdfstring{$b>2a$}{b > 2a}}

The intervals $(2m-1)a\le b\le 2ma$ and $2ma<b<(2m+1)a$, $m\ge 1$, partition the range $b\ge a$. We call the first kind
\emph{linear} and the second \emph{quadratic}, by analogy with the one-heap game~\cite{LM} and because of the period lengths
found below. Theorem~\ref{t:three} is the linear range $m=1$.

\begin{theorem}\label{t:inst}
Let $m\in\{2,3,4\}$, $1\le a\le 5$ and $(2m-1)a\le b\le 2ma$. Put $p=2ma+b$ and $r=2mb+a$. Then in $T(a,b)$:
\begin{itemize}
\item[(A)] $\G(x+p,\,y+r)=\G(x,y)$ for all $y\ge x$;
\item[(B)] $\G\bigl(x+(2m+1)(a+b),\,y+(2m+1)(a+b)\bigr)=\G(x,y)$ whenever $p\le x\le y<x+(2m-1)(b-a)$.
\end{itemize}
\end{theorem}

These are $60$ pairs $(a,b)$; $33$ of them are coprime, and the others are multiples of coprime pairs in the list, hence
equivalent to them by Theorem~\ref{t:class}. The vector $(p,r)$ equals $2m\,u+v$, and for $m=1$ it is the vector $w_1$
of Section~\ref{s:easy}.

\begin{corollary}
Each game in Theorem~\ref{t:inst} is determined by a finite table: with $W=(2m-1)(b-a)$ and $q=(2m+1)(a+b)$, every position
can be reduced, without changing its value, to a position $(x,y)$ with either $x<p$ and $y\le b\fl{x/a}$, or
$p\le x<p+q$ and $x\le y<x+W$.
\end{corollary}

\begin{proof}
By symmetry let $x\le y$. If $x\ge p$ and $y-x\ge W$, subtract $(p,r)$ by (A); repeat. Then $x<p$, or $y-x<W$. In the
second case, if $x\ge p+q$ subtract $(q,q)$ by (B) and repeat. If $x<p$, Theorem~\ref{t:sat} allows us to lower $y$ to
$b\fl{x/a}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:inst}]
For each pair we apply Theorem~\ref{t:reduce}; conditions \eqref{e:pr} hold since $r-p=(2m-1)(b-a)$ and $m\ge 2$. The
hypotheses are verified by a certificate. A table $D$ of candidate values on a rectangle $[0,X)\times[0,Y)$, with
$X\ge 3p+r+a+b$ and $Y$ large enough to contain all positions occurring in (H1)--(H3) after saturation, is produced by a
program outside Lean. Lean then checks, by evaluation in its kernel, (i) that $D$ satisfies the mex rule at every cell of
the rectangle, which implies $D=\G$ there by induction, and (ii) that $D$ satisfies the equalities (H1)--(H3). The
table is not trusted: if it were wrong, check (i) would fail. The rectangle is $38\times 46$ for $T(1,3)$ and
$610\times 961$ for $T(5,40)$.
\end{proof}

Figure~\ref{f:three} (right) shows $T(1,3)$. Two differences from the case $b\le 2a$ are visible in the data and explain
the form of Theorem~\ref{t:reduce}. First, for $m\ge 2$ the translation (A) fails just below the diagonal in every game
we computed, whereas for $m=1$ it extends to $x\le y+2c$. Second, as a consequence, the translation by $w$ and its mirror
image no longer overlap, so the diagonal period in the band does not follow from (A) and has to be established separately
as (B).

\subsection{All games in the linear ranges with \texorpdfstring{$m\le 14$}{m <= 14}}
For fixed $m$ the certificate can be made symbolic. Write $\alpha=b-(2m-1)a$ and $\beta=2ma-b$, so that $a=\alpha+\beta$ and
$b=2m\alpha+(2m-1)\beta$.

\begin{theorem}\label{t:m2}
Let $2\le m\le 14$. For all $a\ge 1$ and $(2m-1)a\le b\le 2ma$, statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst}
hold in $T(a,b)$, with $(p,r)=(2ma+b,2mb+a)$.
\end{theorem}

\begin{proof}[Proof (computer-assisted; not formalized in Lean)]
Fix $m$. The interval $[2m-1,2m]$ of ratios $b/a$ is cut at $13/4$, $10/3$, $7/2$, $11/3$ for $m=2$, and at
$2m-1+\tfrac13$, $2m-1+\tfrac12$, $2m-1+\tfrac23$ for $3\le m\le 14$; the end point $b=2ma$ is treated as a piece of its own.
For each piece we give a \emph{symbolic table}: on each axis a list of breakpoints of the form $i\alpha+j\beta$ with fixed
integers $i,j\ge 0$, and one value in $\{0,1,2,3\}$ for each cell between consecutive breakpoints. For every
$\alpha,\beta$ in the piece this defines a function $D$ on the window $[0,3p+r+a+b)\times[0,Y)$, where $Y=2p+2r+2b$ for
$m\le 3$ and $Y=6mb+a+1$ for $m\ge 4$. We verify that, for all integers $\alpha,\beta\ge 0$ in the piece, $D$ satisfies the
mex rule at every point of the window and the equalities (H1)--(H3); then $D=\G$ on the window and
Theorem~\ref{t:reduce} applies (in Lean, these are exactly the hypotheses of \lean{certifiedD}).

The verification is a finite computation in linear integer arithmetic. The breakpoints and all shifts ($a$, $b$, $a+b$,
$p$, $r$, $p+r$) are linear forms in $\alpha,\beta$. For each cell and each shift, the cells that the shifted point can
reach, for some admissible $\alpha,\beta$, are found by feasibility queries to the SMT solver Z3; for every combination of
reachable cells one checks the required property on the table values, and a combination that violates it must be
infeasible. For $m=2$ no combination violates it; for larger $m$ some do, and all of them are infeasible. The breakpoint
lists are also checked to be ordered and to start at $0$, and the pieces to cover $[2m-1,2m]$. The tables have about
$135\times135$ cells per piece for $m=2$ and $2810\times2833$ for $m=14$; the check takes $3$ seconds for $m=2$ and about
eight minutes for $m=14$ on a large machine. Changing one table entry makes it fail. Independently, the tables for $m\le 6$
were instantiated for $170$ games, including the end points of the pieces, and agree with directly computed values on the
whole window.
\end{proof}

The symbolic tables were obtained by fitting the breakpoints of computed games with $7\le a\le 19$. The proof relies on
the correctness of Z3 and of a script of under $200$ lines; it is not checked by the Lean kernel. The tables of different
pieces are distinct, so for instance the window table of $T(a,b)$ with $3a<b<4a$ takes exactly five combinatorial forms.
The number of cells grows with $m$, so this method treats one value of $m$ at a time; the cut points, however, follow the
same pattern for every $m\ge 3$, which suggests that a description uniform in $m$ exists.

\subsection{The ranges \texorpdfstring{$2ma<b<(2m+1)a$}{2ma < b < (2m+1)a}}
In these ranges no vector satisfies (A) on the whole half-plane $y\ge x$ in the games we searched, but a translation
exists once a thin strip above the diagonal is excluded. An exhaustive search over all vectors up to about two diagonal
periods, in thirteen games, found in each game that the vectors valid from a small distance $D$ on are exactly the multiples of
\begin{equation}\label{e:wq}
  w=2(b-ma)\,u+a\,v=\bigl(a(3b-2ma),\ 2b(b-ma)+a^2\bigr).
\end{equation}
At the two ends of the range, $b=2ma$ and $b=(2m+1)a$, this is $a$ times the vector $2m\,u+v$, respectively
$2(m+1)\,u+v$, of the neighbouring linear range.

\begin{theorem}\label{t:quad}
For each pair $(a,b)$ in Table~\ref{tab:quad}, with $(p,r)$ given by \eqref{e:wq}, $q=p+r$, $W=r-p$ and the listed
$D$ and $X_0$, statements {\rm (A$_D$)} and {\rm (B$_D$)} hold in $T(a,b)$.
\end{theorem}

\begin{proof}
Theorem~\ref{t:reduceD}, with certificates as in the proof of Theorem~\ref{t:inst}.
\end{proof}

\begin{table}[!htb]
\centering
\caption{The games of Theorem~\ref{t:quad}.}\label{tab:quad}
\smallskip
\begin{tabular}{@{}cccccc@{}}
\toprule
$(a,b)$ & $m$ & $(p,r)$ & $D$ & $X_0$ & $q$ \\
\midrule
$(2,5)$ & 1 & $(22,34)$ & 2 & 22 & 56 \\
$(3,7)$ & 1 & $(45,65)$ & 6 & 58 & 110 \\
$(3,8)$ & 1 & $(54,89)$ & 3 & 54 & 143 \\
$(4,9)$ & 1 & $(76,106)$ & 12 & 110 & 182 \\
$(4,11)$ & 1 & $(100,170)$ & 4 & 100 & 270 \\
$(5,11)$ & 1 & $(115,157)$ & 20 & 178 & 272 \\
$(5,12)$ & 1 & $(130,193)$ & 10 & 152 & 323 \\
$(5,13)$ & 1 & $(145,233)$ & 10 & 168 & 378 \\
$(2,9)$ & 2 & $(38,94)$ & 2 & 38 & 132 \\
$(3,13)$ & 2 & $(81,191)$ & 6 & 81 & 272 \\
$(3,14)$ & 2 & $(90,233)$ & 3 & 90 & 323 \\
$(2,13)$ & 3 & $(54,186)$ & 2 & 54 & 240 \\
\bottomrule
\end{tabular}
\end{table}

As before, each of these games is determined by a finite table: positions with $x\ge p$ and $y-x\ge W+D$ are reduced by
(A$_D$), positions in the band with $x\ge X_0+q$ by (B$_D$), and the strip $x<p$ is handled by Theorem~\ref{t:sat}. The
game $T(2,5)$ is the second game pictured in~\cite{LSY}; its values are invariant under translation by $(22,34)$ for
$y\ge x+2$, and have period $56$ along the diagonal for $x\ge 22$, $0\le y-x<14$.

\subsection{Further single games, verified outside Lean}\label{ss:more}
For a single game the hypotheses of Theorems~\ref{t:reduce} and~\ref{t:reduceD} form a finite computation. Besides
the Lean certificates above we ran it, for many more games, with a short program that is not checked by Lean.

\begin{proposition}[computer-assisted; not formalized in Lean]\label{p:more}
\begin{itemize}
\item[(i)] Statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst}, with $(p,r)=(2ma+b,2mb+a)$, hold for the $870$ coprime
pairs with $(2m-1)a\le b\le 2ma$ and either $11\le m\le 40$, $a\le 8$, or $41\le m\le 100$, $a\le 2$.
\item[(ii)] Statements {\rm (A$_D$)} and {\rm (B$_D$)}, with $(p,r)$ given by \eqref{e:wq}, $D=a\bigl((2m+1)a-b\bigr)$ and
$X_0=p+q$, hold for the $862$ coprime pairs with $2ma<b<(2m+1)a$, $m\le 10$, $2\le a\le 25$ and $q=p+r\le 30000$.
\end{itemize}
\end{proposition}

\begin{proof}
For each pair the program \lean{experiments/open\_cases.py} computes the values on the window of the reduction theorem
by the mex recursion and checks the hypotheses (H1)--(H3), the saturation bounds and the side conditions \eqref{e:pr}, in
exactly the form of the Lean theorem \lean{certifiedQ} (with $D=0$, $X_0=p$ in case (i)). All $1732$ checks succeed ($870$ and $862$); the
largest window has $82600\times239002$ entries. Theorems~\ref{t:reduce} and~\ref{t:reduceD} then give the statements.
\end{proof}

In (ii) the parameters $D$ and $X_0$ are those of Conjecture~\ref{cj:quad} below, not values fitted game by game; the twelve
games of Theorem~\ref{t:quad} are among the $862$, there with smaller, measured $D$ and $X_0$. The proposition rests on the
correctness of the program and of the array library it uses.

\subsection{The games \texorpdfstring{$T(1,b)$}{T(1,b)} for all \texorpdfstring{$b$}{b}}\label{ss:a1}
For $a=1$ every $b\ge 3$ lies in a linear range, with $m=\lceil b/2\rceil$, and the statements can be proved for all $m$
at once.

\begin{theorem}[computer-assisted; not formalized in Lean]\label{t:a1}
For every $b\ge 3$, statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst} hold in $T(1,b)$. Explicitly:
\begin{itemize}
\item for even $b$: $(p,r)=(2b,\,b^2+1)$, diagonal period $q=(b+1)^2$, band width $W=(b-1)^2$;
\item for odd $b$: $(p,r)=(2b+1,\,b^2+b+1)$, $q=(b+1)(b+2)$, $W=b(b-1)$.
\end{itemize}
\end{theorem}

\begin{corollary}
For all $k\ge 1$ and $b\ge 3$, the value of $(x,y)$ in $T(k,kb)$ is the value of $(\fl{x/k},\fl{y/k})$ in $T(1,b)$
(Theorem~\ref{t:class}). So every game $T(a,b)$ whose ratio $b/a$ is an integer is determined by a finite table.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{t:a1}]
For $3\le b\le 8$ this is Theorem~\ref{t:inst}. Let $b\ge 8$ be even or $b\ge 9$ odd, and write positions in base $b$:
$x=k_xb+j_x$, $y=k_yb+j_y$ with $0\le j_x,j_y<b$. The window of Theorem~\ref{t:reduce} is $[0,X)\times[0,Y)$ with
$X=b^2+7b+2$, $Y=3b^2+1$ for even $b$ and $X=b^2+8b+5$, $Y=3b^2+b+1$ for odd $b$. On it we define a candidate $F$:
\begin{itemize}
\item for $x<p$ (the walls) and for $x\ge p$, $0\le y-x<W$ (the band), $F$ is given by a decision tree. Each inner node tests
a linear inequality, or a parity, in $b$, the digits $k_x,j_x,k_y,j_y$, the two digits of $x$ in base $b+1$ and the two
digits of $y-x$ in base $b-1$; each leaf carries a value in $\{0,1,2,3\}$. The trees have $21$ and $75$ leaves for even
$b$, and $23$ and $151$ leaves for odd $b$;
\item for $x\ge p$ and $y-x\ge W$ we put $F(x,y)=F(x-p,y-r)$; inside the window this is applied at most twice;
\item for $y<x$ we put $F(x,y)=F(y,x)$.
\end{itemize}
The three moves and the translations by $(p,r)$ and $(q,q)$ change the base-$b$ digits by fixed amounts with at most one
borrow or carry; for even $b$, for instance, $p=2\cdot b$, $r=b\cdot b+1$ and $q=(b+2)\,b+1$. The digits in base $b\pm1$
are obtained from those in base $b$ by a case distinction with a bounded number of cases, since
$x=k_x(b+1)+(j_x-k_x)$ and $y-x=(k_y-k_x)(b-1)+(k_y-k_x+j_y-j_x)$ and all digits are at most $3b+2$ in the window. Therefore each of
the statements ``$F$ satisfies the mex rule at every point of the window'' and ``$F$ satisfies (H1), (H2), (H3)'' is a
formula of linear integer arithmetic in the five variables $b,k_x,j_x,k_y,j_y$. The SMT solver Z3 finds no
counterexample with $b\ge 8$ even, and none with $b\ge 9$ odd. By induction the first statement gives $F=\G$ on the
window. The remaining hypotheses of Theorem~\ref{t:reduce}, conditions \eqref{e:pr} and the saturation bounds, are
inequalities between polynomials in $b$ (for instance $Y_1=2b^2-1$) and are checked directly.
\end{proof}

Since $F$ is defined above the band by the translation itself, (H1) and (H2) hold by construction; the content of the
verification is the mex rule, in particular at the points above the band, and the diagonal period (H3). The choice of
digits is suggested by the game: for even $b$ the diagonal period is $(b+1)^2$ and the band width $(b-1)^2$, and the
moves change $y-x$ by multiples of $b-1$.

The trees were obtained by fitting computed tables for $8\le b\le 27$; before the solver was run they reproduced the tables
for $b\in\{30,36,44\}$ and $\{31,37,45\}$ without error. As independent checks, the candidate was afterwards compared with
the computed table on the whole window for sixteen values of $b$ up to $67$ (up to $6.8\cdot10^7$ entries each), without
a difference; the solver confirms that the digit conversions used in the encoding always have a solution; and changing
the value of one leaf makes the solver return a counterexample. The proof relies on Z3, on a script of about $250$
lines (\lean{scripts/a1\_uniform.py}) and on the tree files; it is not checked by the Lean kernel.

\subsection{The games \texorpdfstring{$T(2,4m-1)$}{T(2,4m-1)} for all \texorpdfstring{$m$}{m}}\label{ss:a2}
The method of Theorem~\ref{t:a1} is not limited to $a=1$. For $a=2$ the odd values of $b$ in linear ranges are $b=4m-1$.

\begin{theorem}[computer-assisted; not formalized in Lean]\label{t:a2}
For every $m\ge 2$, statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst} hold in $T(2,b)$ with $b=4m-1$. Explicitly
\[
(p,r)=\Bigl(2b+1,\ \tfrac{b^2+b+4}{2}\Bigr),\qquad q=\tfrac{(b+2)(b+3)}{2},\qquad W=\tfrac{(b-1)(b-2)}{2}.
\]
\end{theorem}

By Theorem~\ref{t:class} this also determines $T(2k,(4m-1)k)$ for every $k\ge 1$. For $m\le 14$ the statement is contained in
Theorem~\ref{t:m2}; it is new for $m\ge 15$.

\begin{proof}
For $m=2,3$ this is Theorem~\ref{t:inst}. Let $m\ge 4$. The window is $[0,X)\times[0,Y)$ with $X=(2m+7)b+7$ and
$Y=(6m-1)b+1$. We proceed as in the proof of Theorem~\ref{t:a1}, with two changes. First, a low digit $j$ in base $b$,
$b+2$ or $b-2$ is split as $j=2h+e$ with $e\in\{0,1\}$, and the trees test $h$ and $e$ in place of $j$. Second, since $p$, $r$,
$q$, $W$, $X$, $Y$ now have high digits that are linear in $m$ (for instance $r=2m\cdot b+2$), the tests may also compare a
high digit with a multiple of $m$ plus a constant. The trees have $52$ leaves (walls) and $264$ leaves (band). With
$b=4m-1$ substituted, the mex rule on the window and (H1), (H2), (H3) are formulas of linear integer arithmetic in
$m$ and the digits. Z3 finds no counterexample with $m\ge 4$; the mex rule was submitted in $64$ cases, according to the
parities of four digits, to whether the point lies in the band, and to whether it lies on the walls.
\end{proof}

The trees were fitted on computed tables for $15\le b\le 47$; the band tree needed three rounds in which every
entry it got wrong on the tables up to $b=63$ was added to the training data. Afterwards the candidate agreed with the
computed table on the whole window for $b\in\{15,19,31,67,75,91\}$ (up to $6.0\cdot 10^7$ entries). Changing one leaf of either tree makes the solver return a counterexample. The digit forms of the window bounds used in the encoding were
compared with the bounds of Theorem~\ref{t:reduce}, and its side conditions were checked, for $4\le m\le 250$. The script is
\lean{scripts/fam\_uniform.py} (about $290$ lines).

For the other family with $a=2$ and $b$ odd, $b=4m+1$ in the quadratic ranges, the same fitting procedure did not
produce a correct candidate for the band, so that case remains open (Conjecture~\ref{cj:quad}).

\subsection{The games \texorpdfstring{$T(3,b)$}{T(3,b)} in the linear ranges, and all linear ranges with \texorpdfstring{$a\le 3$}{a<=3}}\label{ss:a3}
For $a=3$ the values of $b$ in linear ranges that are not multiples of $3$ are $b=6m-2$ and $b=6m-1$.

\begin{theorem}[computer-assisted; not formalized in Lean]\label{t:a3}
For every $m\ge 2$ and $b\in\{6m-2,\,6m-1\}$, statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst} hold in $T(3,b)$,
with $(p,r)=(6m+b,\,2mb+3)$, $q=p+r$ and $W=(2m-1)(b-3)$.
\end{theorem}

\begin{proof}
For $m=2,3$ this is Theorem~\ref{t:inst} ($b=10,11,16,17$). For $m\ge 4$ the proof is that of Theorem~\ref{t:a2} with low
digits split as $j=3h+e$, $e\in\{0,1,2\}$. The windows are $X=(2m+7)b+12$, $Y=(6m-1)b+1$ for $b=6m-2$ and $X=(2m+7)b+9$,
$Y=6mb+1$ for $b=6m-1$; the trees have $53$ and $358$ leaves, respectively $29$ and $320$ leaves. Z3 finds no
counterexample to the mex rule ($64$ cases per family) or to (H1), (H2), (H3).
\end{proof}

The trees were fitted on tables for $b\le 53$ and refined on tables up to $b=77$; afterwards the candidates agreed with the
computed tables on the whole window for $b\in\{82,94,106\}$ and $b\in\{83,95,107\}$ (up to $5.3\cdot10^7$ entries each).
The digit forms of the window bounds and the side conditions were checked for $4\le m\le 167$. The longest single solver
case took about twelve hours. Changing one leaf of any of the four trees makes the solver return a counterexample
(for the two band trees this test was stopped once counterexamples had been found, before all $32$ cases had finished).

\begin{corollary}\label{c:a3}
Statements {\rm (A)} and {\rm (B)}, transported by Theorem~\ref{t:class} where $a$ and $b$ are not coprime, hold for every
pair with $a\le 3$ and $(2m-1)a\le b\le 2ma$, for every $m\ge 2$.
\end{corollary}
\begin{proof}
For $a=1$ this is Theorem~\ref{t:a1}. For $a=2$, $b$ is either $4m-1$ (Theorem~\ref{t:a2}) or even, and then
$T(2,b)$ is determined by $T(1,b/2)$. For $a=3$, $b$ is $6m-2$ or $6m-1$ (Theorem~\ref{t:a3}) or a multiple of $3$, and
then $T(3,b)$ is determined by $T(1,b/3)$.
\end{proof}

\section{Experiments and conjectures}\label{s:conj}

Nothing in this section is proved. All computations use the mex recursion directly; the programs are in the repository.

\begin{conjecture}\label{cj:AB}
Statements {\rm (A)} and {\rm (B)} of Theorem~\ref{t:inst} hold for all $m\ge 15$ and all $a\ge 4$, $(2m-1)a\le b\le 2ma$.
\end{conjecture}

Before Theorem~\ref{t:m2} was available we tested the statements on $1500\times1500$ tables for the $105$ pairs with
$m\in\{2,3,4\}$ and $a\le 7$, without exception. For larger $m$ the evidence is the pattern of Theorem~\ref{t:m2} and the $870$
games of Proposition~\ref{p:more}, which reach $m=100$. By
Theorem~\ref{t:reduce} the conjecture is a finite statement for each pair, but the window grows with $a$ and $b$.
The method of Theorem~\ref{t:m2} should apply to each fixed $m$, but not to all $m$ at once. For $a\le 3$ the same statement is
Corollary~\ref{c:a3}; whether the digit method works for every fixed $a$ is open.

\begin{conjecture}[local rule below the diagonal]\label{cj:swap}
In the setting of Conjecture~\ref{cj:AB}, let $w=(2ma+b,2mb+a)$ and $W=(2m-1)(b-a)$, and let $Q=(x,y)$ with $-W\le y-x<0$,
away from the coordinate axes. Then $\G(Q+w)=\G(Q)$, except that
\begin{itemize}
\item $\G(Q+w)=3$ if $\bigl(\G(Q);\G(Q-u),\G(Q-v),\G(Q-s)\bigr)$ is $(1;2,0,3)$ or $(1;3,0,2)$;
\item $\G(Q+w)=1$ if it is $(3;0,1,2)$ or $(3;0,2,1)$.
\end{itemize}
\end{conjecture}

Tested on $16$ pairs with $m\in\{2,3,4\}$; a weaker form (the values at $Q$ and $Q+w$ are equal or are $\{1,3\}$, for
$-c\le y-x<0$) was tested on all $105$ pairs. We also observed, on $12$ games, that in the interior of this region the six
values at $Q-2u$, $Q-u-v$, $Q-2v$, $Q-2u-v$, $Q-u-2v$, $Q-2u-2v$ take only $20$ of the $4^6$ possible combinations. A proof
that only these occur would imply Conjectures~\ref{cj:AB} and~\ref{cj:swap}; we do not have one.

\emph{Five shapes.} The symbolic tables of Theorem~\ref{t:m2} were first found for $m=2$, as follows. For the $166$ coprime pairs with
$5\le a\le 23$ and $3a<b<4a$, the window table with equal consecutive rows and columns merged took exactly five forms, one
for each interval of $b/a$ cut out by $13/4$, $10/3$, $7/2$ and $11/3$, and within an interval every breakpoint was a fixed
integer combination of $\alpha=b-3a$ and $\beta=4a-b$. Tables fitted on games with $7\le a\le 19$ reproduced the $33$ games
with $24\le a\le 29$ exactly, and the solver then verified them for all parameters. Figure~\ref{f:shapes} shows two games in
the same interval and one in another. Theorem~\ref{t:class} explains why the shape can only change when the order of two
combinations $aI+bJ$ changes.

\begin{figure}[!htb]
\centering
\includegraphics[width=\textwidth]{figs/shapes.pdf}
\caption{Nim-values of three games with $3a<b<4a$. The first two have $b/a$ in the same interval $(10/3,7/2)$ and the
same combinatorial shape; the third has $b/a\in(11/3,4)$.}\label{f:shapes}
\end{figure}

\begin{conjecture}[the remaining ranges]\label{cj:quad}
Let $m\ge 1$, $2ma<b<(2m+1)a$ and $\gcd(a,b)=1$, and let $(p,r)$ be given by \eqref{e:wq}, $q=p+r$, $W=r-p$. Then
{\rm (A$_D$)} and {\rm (B$_D$)} hold with $D=a\bigl((2m+1)a-b\bigr)$ and $X_0=p+q$.
\end{conjecture}

By Proposition~\ref{p:more} the conjecture holds for the $862$ coprime pairs with $a\le 25$, $m\le 10$ and $q\le 30000$; it
was first tested for the $95$ of them with $a\le 12$, $m\le 4$ and $q\le 3000$, on tables of side $3q+2p$.
The smallest admissible $D$ equals $a((2m+1)a-b)$ in $48$ of these games and is smaller in the others; the smallest
admissible $X_0$ is $p$ in $61$ games and never exceeds $p+0.35\,q$. Here $q=(a+b)\bigl(2b-(2m-1)a\bigr)$ grows
quadratically with the moves, in contrast to $(2m+1)(a+b)$ in the linear ranges; a similar contrast is known for the
one-heap game~\cite{LM}. Together with Conjecture~\ref{cj:AB}, this would give a translation vector for every $b>2a$:
$2m\,u+v$ in the linear ranges and \eqref{e:wq} in the others, the two agreeing up to the factor $a$ where the ranges meet.
One consistency check is available: far above the diagonal, Theorem~\ref{t:sat} shows that $\G(x,y)$ is the value of the
one-heap game $\{a,b,a+b\}$ at $x$, so the first coordinate of any translation vector must be a multiple of the period of
that game. For the $140$ coprime pairs with $a\le 9$ and $2a<b\le 7a$ we computed that period, and it equals the first
coordinate $p$ of our vector in every case ($2ma+b$ in the linear ranges, $a(3b-2ma)$ in the others); for $2a<b<3a$ this
agrees with the heap period $a(3b-2a)$ of~\cite{LM}, and for $(a,b)=(2,5)$ with the period $22$ noted in~\cite{LSY}.
We do not know why the margin $D$ appears.

\section{Formalization}\label{s:lean}

The theorems of Sections~3--6 that are not marked ``computer-assisted'' (that is, all except Theorems~\ref{t:m2}, \ref{t:a1}, \ref{t:a2}, \ref{t:a3}, Proposition~\ref{p:more} and Corollary~\ref{c:a3}) are verified in Lean~4~\cite{Lean4} (version 4.36.0) with Mathlib~\cite{Mathlib}
(v4.36.0). The development contains no \lean{sorry}, no additional axioms and no \lean{native\_decide}; the theorems
depend only on Lean's standard axioms. In each case the statement is about an arbitrary function satisfying the
Sprague--Grundy property, and existence and uniqueness of such a function are proved separately, so the results are not
vacuous. We did not use a library of combinatorial game theory; the definitions are self-contained and short.

The certificates of Theorems~\ref{t:inst} and~\ref{t:quad} store the table as base-$4$ digits of natural numbers and are checked by kernel
evaluation; the largest takes about nine minutes and $80$~GB of memory. Table~\ref{tab:lean} lists the Lean names.
The Lean sources, the symbolic tables of Theorem~\ref{t:m2} and the scripts that reproduce every number in
Section~\ref{s:conj} are in the repository
\begin{center}\url{https://github.com/ChakrawarShubham/leaper-subtraction-games-lean}.\end{center}
The Lean sources referred to in this paper are the directory \lean{lean/src}, whose git tree hash is
\lean{6477707cb7d2b04197bdfd15f96d519b51dd3857}.
An independent replay of all $104$ modules of the development with \lean{leanchecker}, the stand-alone kernel checker
distributed with Lean, passed on 24~November 2026 (Mathlib was taken from its compiled files, not replayed).

\begin{table}[H]
\centering
\caption{Lean names of the main statements.}\label{tab:lean}
\smallskip
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean name \\
\midrule
Theorem~\ref{t:two}, $n=2$ & \lean{TwoMove.twoMove\_sg} \\
Theorem~\ref{t:two}, any dimension & \lean{VecTwoMove.vecTwoMove\_sg} \\
Corollary~\ref{c:leaper} & \lean{Leaper.leaper\_sg\_general}, \lean{leaper\_sg\_closed\_form} \\
Theorem~\ref{t:band} & \lean{Leaper.band\_outside}, \lean{band\_sharp} \\
Theorem~\ref{t:three} & \lean{ThreeMove.threeMove\_main}, \lean{value\_small}, \lean{translation}, \\
 & \lean{diag\_period}, \lean{upper\_formula}, \lean{far\_value} \\
Theorem~\ref{t:class} & \lean{ThreeMove.class\_transfer} \\
Theorem~\ref{t:sat} & \lean{ThreeMove.sat} \\
Theorem~\ref{t:reduce} & \lean{ThreeMove.reduce}, \lean{certifiedD} \\
Theorem~\ref{t:inst} & \lean{ThreeMove.three\_$a$\_$b$}, one per game \\
Theorem~\ref{t:reduceD} & \lean{ThreeMove.reduceD}, \lean{certifiedQ} \\
Theorem~\ref{t:quad} & \lean{ThreeMove.threeQ\_$a$\_$b$}, one per game \\
\bottomrule
\end{tabular}
\end{table}

\section{What a reader must trust}\label{s:trust}

To trust the theorems of the first kind in Section~\ref{ss:status}, a reader needs to check that the Lean statements say
what this paper says, and nothing else of ours. For the three-move game the statements use two definitions (file
\lean{ThreeDefs.lean}; Unicode symbols are rendered as mathematics):

\begin{alltt}\small
def Move (a b x y x' y' : \(\N\)) : Prop :=
  (a \(\le\) x \(\land\) b \(\le\) y \(\land\) x' = x - a \(\land\) y' = y - b) \(\lor\)
  (b \(\le\) x \(\land\) a \(\le\) y \(\land\) x' = x - b \(\land\) y' = y - a) \(\lor\)
  (a + b \(\le\) x \(\land\) a + b \(\le\) y \(\land\) x' = x - (a + b) \(\land\) y' = y - (a + b))

def IsSG (a b : \(\N\)) (G : \(\N\) \(\to\) \(\N\) \(\to\) \(\N\)) : Prop :=
  \(\forall\) x y, (\(\forall\) x' y', Move a b x y x' y' \(\to\) G x' y' \(\ne\) G x y) \(\land\)
         (\(\forall\) w, w < G x y \(\to\) \(\exists\) x' y', Move a b x y x' y' \(\land\) G x' y' = w)
\end{alltt}

The statements for the two games pictured in~\cite{LSY} are, verbatim up to line breaks:

\begin{alltt}\small
theorem three_1_5 \symbol{123}G : \(\N\) \(\to\) \(\N\) \(\to\) \(\N\)\symbol{125} (hG : IsSG 1 5 G) :
    (\(\forall\) x y, x \(\le\) y \(\to\) G (x + 11) (y + 31) = G x y) \(\land\)
    (\(\forall\) x y, 11 \(\le\) x \(\to\) x \(\le\) y \(\to\) y < x + 20 \(\to\) G (x + 42) (y + 42) = G x y)

theorem threeQ_2_5 \symbol{123}G : \(\N\) \(\to\) \(\N\) \(\to\) \(\N\)\symbol{125} (hG : IsSG 2 5 G) :
    (\(\forall\) x y, x + 2 \(\le\) y \(\to\) G (x + 22) (y + 34) = G x y) \(\land\)
    (\(\forall\) x y, 22 \(\le\) x \(\to\) x \(\le\) y \(\to\) y < x + 12 + 2 \(\to\) G (x + 56) (y + 56) = G x y)
\end{alltt}

The other $70$ statements have the same form with other constants, and the general theorems are stated in the same
vocabulary; subtraction is truncated subtraction on $\N$, which is why each move carries its inequalities. That a
function with property \lean{IsSG} exists and is unique is \lean{ThreeMove.sg\_isSG} and \lean{ThreeMove.IsSG.unique}.

Behind the statements one trusts the Lean kernel and the three axioms named in Section~\ref{ss:status}. The certificates
are checked by evaluation inside the kernel (\lean{decide +kernel}), so the kernel's built-in arithmetic on natural
numbers is part of what is trusted; compiled code is not (\lean{native\_decide} is not used). The tables, the programs that
produced them, Mathlib's proofs and the AI system that wrote the proofs are not trusted: they are checked.

For Theorem~\ref{t:m2} one must trust more: the solver Z3, the checking script \lean{check\_symbolic.py} (under
$200$ lines), and the correspondence, which is not machine-checked, between the conditions that the script verifies and
the hypotheses of \lean{certifiedD}. For Proposition~\ref{p:more} one must trust the program \lean{open\_cases.py}
(under $100$ lines), the Python interpreter and the NumPy library. For Theorem~\ref{t:a1} one must trust Z3, the script
\lean{a1\_uniform.py} and its encoding of the window bounds in digits, which was compared with the bounds of the theorem
numerically for $b<400$. The same holds for Theorems~\ref{t:a2} and~\ref{t:a3} with the script \lean{fam\_uniform.py}, where the comparison was made for $m\le 250$ and $m\le 167$ respectively.

\section{Limitations}\label{s:limits}

\begin{itemize}
\item \emph{No human expert has checked the work.} The Lean theorems are checked by the kernel. The rest, including the
claim of novelty, the choice of what to state, and the paper-only arguments listed in Section~\ref{ss:status}, has not
been reviewed by a specialist in combinatorial games.
\item \emph{The general problem is open.} For $b>2a$ we prove the two statements for thirteen values of $m$ in the linear
ranges and, for $a\le 3$, for all $m$; otherwise only for single games. For $a\ge 4$ we have no proof that is uniform in $m$, and in the ranges
$2ma<b<(2m+1)a$ no result beyond single games and their multiples; the formula \eqref{e:wq}, the margin $D$ and the start $X_0$ of the
band are fitted to data.
\item \emph{Theorem~\ref{t:m2} is weaker than the others.} It is not checked by the Lean kernel. The independent
comparison of its tables with computed games covers $m\le 6$ only; for $7\le m\le 14$ the tables were checked by the
solver alone.
\item \emph{The proofs verify, they do not explain.} Theorems~\ref{t:inst}, \ref{t:m2} and~\ref{t:quad} are established
by certificates. They show that the pattern holds and give no reason for the vector $2m\,u+v$ or for \eqref{e:wq}.
\item \emph{Values, not strategies in closed form.} For $b>2a$ a game is ``solved'' in the sense that every value is
found by reduction to a finite table (up to $610\times961$ entries); we give no closed formula for the table.
\item \emph{Cost.} The largest Lean certificate needs about $80$~GB of memory. The $72$ certificates are checked one
file at a time; only four of them are part of the default build of the library.
\item \emph{A small area.} These games were introduced recently and few people work on them. The result should be read as
a contribution to that topic, and as a test of how far computer search and formal proof reach in it.
\end{itemize}

\section*{Use of AI and acknowledgements}
The computational exploration, the formulation of the conjectures, the Lean proofs and the first draft of this text were
produced by an AI system (Claude, Anthropic) working under the author's direction. Correctness of the theorems rests on
the Lean kernel and, for the results marked computer-assisted, on the solver and the programs named in Section~\ref{s:trust}, not on the AI system or on the author's reading of the proofs. The literature search was also carried
out with the system and is limited as described in Section~\ref{ss:novelty}.

\end{document}